\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[letterpaper,textwidth=6.10in,textheight=8.76in,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Bilinear extension and totally incomparable weak Hilbert spaces},
  pdfauthor={Samir Hamad},
  pdfsubject={Functional analysis},
  pdfkeywords={Bilinear extension, weak Hilbert spaces, Banach lattices, type, cotype}}
\newcommand{\K}{\mathbb K}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\W}{\mathcal W}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\spanof}{span}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title[Bilinear extension and weak Hilbert spaces]
{Bilinear extension and totally incomparable\\ weak Hilbert spaces}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{December 31, 2026}
\subjclass[2020]{Primary 46B03, 46B20. Secondary 46B42, 46M05, 47A20}
\keywords{Bilinear forms, extension of operators, weak Hilbert spaces,
total incomparability, subquotients, Rademacher type, Banach lattices}

\begin{document}
\begin{abstract}
For each $\eps>0$ we construct a separable superreflexive Banach lattice
$X$ which fails type $2$ although every bounded bilinear form on a
product of two subspaces of $X$ extends to $X\times X$ with norm at
most $1+\eps$ times its original norm. This answers a question of Sofi.
The same bound holds for products of subspaces of two subquotients
of $X$ and for the analogous products on the dual side. Every bounded operator from
a subquotient of $X^*$ to a subquotient of $X$ is compact. In particular,
neither space has an infinite-dimensional Hilbertian subquotient.
Nevertheless, in every $n$-dimensional subspace of any of these
subquotients one can find a $(1+\eps)$-Euclidean, $(1+\eps)$-complemented
subspace of codimension at most $\rho(n)$, where $\rho$ is any
nondecreasing unbounded sequence of nonnegative integers fixed before
the construction.
\end{abstract}
\maketitle

\section{Introduction}

Suppose that every bounded bilinear form on $E\times E$, for every
closed subspace $E$ of a Banach space $X$, extends to a bounded
bilinear form on $X\times X$. Must $X$ have type $2$?
This is Question~3.22 of Sofi~\cite{Sofi}. We give a negative answer
even when the two subspaces can be chosen independently and the
extension bound is arbitrarily close to one.

To recall why type $2$ suffices, let $E,G\subset X$ and let $b$ be
a bounded bilinear form on $E\times G$. If $X$ has type $2$, then
so does $G$, and $G^*$ has cotype $2$ by duality. Maurey's extension
theorem \cite{Maurey} extends $e\mapsto b(e,\cdot)$ from $E$ to an
operator $T\colon X\to G^*$. Applying the theorem again, now with
target $X^*$, extends $g\mapsto[x\mapsto (Tx)(g)]$ from $G$ to $X$.
This gives the required form on $X\times X$.

In the other direction, Castillo, Garc\'ia, Defant,
P\'erez-Garc\'ia and Su\'arez \cite{CGDPS} proved that extension from
all subspaces implies type $p$ for every $1\le p<2$. They also deduced
the extension property for operators into $\ell_2$ and hence weak
type $2$. Fern\'andez-Unzueta \cite{FU} studied the formulation for
products of independently chosen subspaces.

We work over $\K=\R$ or $\mathbb C$ and take $\N=\{1,2,\ldots\}$.
Subspaces are closed unless
otherwise specified, and operators are bounded and linear. Bilinear
forms are scalar-valued and linear in both variables, also over
$\mathbb C$. A \emph{subquotient} of $D$ is a space $E/F$ with its
quotient norm, where $F\subset E\subset D$. This includes $D$ itself.
Two spaces are \emph{totally incomparable} if no infinite-dimensional
subspace of one is isomorphic to a subspace of the other. We call a space \emph{Hilbertian} if
it is isomorphic to a Hilbert space.

Write $d(U,V)$ for the infimum of $\|J\|\|J^{-1}\|$ over isomorphisms
$J$ from $U$ onto $V$. A finite-dimensional space $W$ is
$C$-Euclidean if $d(W,\ell_2^{\dim W})\le C$. A subspace $W$ of $A$
is $C$-complemented in $A$ if it is the range of a projection on $A$
of norm at most $C$.

\newpage
\begin{theorem}\label{main}
Let $\eps>0$ and let $\rho\colon\N\to\{0,1,\ldots\}$ be nondecreasing
and unbounded. There exists an infinite-dimensional separable
superreflexive Banach sequence lattice $X$ over $\K$ with a normalized
$1$-unconditional basis having the following properties. Put $Y=X^*$.
\begin{enumerate}
\item\label{it:compact}
Every operator from a subquotient of $Y$ to a subquotient of $X$
is compact. Every such pair is totally incomparable. Neither $X$ nor
$Y$ has an infinite-dimensional subquotient which is Hilbertian or
isomorphic to its own dual.
\item\label{it:bilinear}
Fix $D\in\{X,Y\}$ and take any two subquotients $A,B$ of $D$.
If $E\subset A$ and $G\subset B$, then every bounded bilinear form
$b\colon E\times G\to\K$ extends to a bilinear form
$\widetilde b\colon A\times B\to\K$ with
$\|\widetilde b\|\le(1+\eps)\|b\|$.
\item\label{it:hilbert}
For every subquotient $A$ of either $X$ or $Y$, every subspace
$E\subset A$ and every Hilbert space $H$, each operator $S\colon E\to H$
extends to $\widetilde S\colon A\to H$ with
$\|\widetilde S\|\le(1+\eps)\|S\|$.
\item\label{it:type}
The space $X$ has cotype $2$ and fails type $2$. There are a subspace
$E_0\subset X$, a separable reflexive Banach sequence lattice $Z$ of
cotype $2$ and a compact operator $S_0\colon E_0\to Z$ with no
bounded extension to $X$.
\item\label{it:geometry}
Let $A$ be any subquotient of either $X$ or $Y$. Every $n$-dimensional
subspace $H\subset A$ contains a subspace $W$ with
\[
  n-\dim W\le\min\{\rho(n),\eps n\},\qquad
  d(W,\ell_2^{\dim W})\le1+\eps .
\]
There is a projection from $A$ onto $W$ of norm at most $1+\eps$.
Every such $A$ is a weak Hilbert space and has the metric approximation
property.
\end{enumerate}
\end{theorem}

\subsection*{Consequences for extension}
Taking $A=B=X$ and $E=G$ in part~\eqref{it:bilinear} gives the
counterexample to Sofi's Question~3.22. The two ambient spaces in
that part are subquotients of a common $D$. For example, taking $A=B=Y$
and $G=Y$ gives extensions of all operators $T\colon E\to X$ on
subspaces of $Y$ by applying the theorem to $(e,y)\mapsto(Te)(y)$.
By part~\eqref{it:compact} every such extension is compact.
Taking $A=B=X$ in the same argument gives extensions of operators
from subspaces of $X$ into $Y$.

We use the terminology of Casazza and Nielsen \cite{CN}.
Property $M_2$ means that operators from subspaces into $\ell_2$ admit
extensions to the whole space. The Maurey extension property (MEP)
requires the same for every Banach space of cotype $2$. By parts
\eqref{it:hilbert} and~\eqref{it:type}, Hilbert-valued extension does
not force type $2$, answering \cite[Problem~7.4.8]{AK} and the first
part of \cite[Problem~4.19]{Sofi}. The same example answers negatively
the question in \cite[p.~2]{CN} whether $M_2$ implies the MEP.
The converse of Maurey's theorem for the full MEP is a different
question. For Banach lattices it is known by \cite[Theorem~2.5(ii)]{CN}.

\subsection*{The dimension bound}
For the geometry of weak Hilbert spaces and the decomposition of a
finite-dimensional space into a Euclidean summand and a small remainder,
see \cite{Pisier} and \cite[Sections~3--4]{JN}. Here the bound on
the remainder is fixed in advance. For instance, take
$\rho(n)=\lfloor\log_2\log_2(n+1)\rfloor$. For $n=10\,000$ the theorem
gives a subspace of dimension at least $9\,997$ with both constants
at most $1+\eps$. The projection acts on the entire subquotient.
The example depends on $\rho$ and $\eps$. Corollary~\ref{sharp}
explains why a bounded dimension loss would force the whole space
to be Hilbertian.

\subsection*{Outline of the proof}
We construct $Y$ first. Its norm is a supremum of weighted Euclidean
norms. Far out in the coordinates we may take the maximum of many
weights at the cost of a single factor. Expanding a fixed limiting
weight through several levels of the recursion gives decay on
successive blocks. This proves compactness in Section~\ref{sec:compact}.

The bilinear extension argument compares two projective tensor norms.
For a tensor in $E\otimes G$ we start with a representation in the
larger spaces. One orthogonal projection in the coefficient space
puts the two factors back in $E$ and $G$ simultaneously. On the $X$
side we choose a basis of its range so that the $j$th vector in
\emph{each} factor vanishes in the first $\lceil j/2\rceil-1$
coordinates. This uses at most $j-1$ linear conditions. The estimate
of Section~\ref{sec:sampling} then applies to both factors. On the
$Y$ side an average over Gaussian vectors serves the same purpose.
Section~\ref{sec:tensor} gives the argument for arbitrary subquotients.

\subsection*{Notation and duality}
The symbols $e_k$ and $|\cdot|_2$ denote
the coordinate vectors and the Euclidean norm. We write $B_V$ for the
closed unit ball of a normed space $V$. Coordinate projections
are written $P_I$. We use the bilinear pairing $x(y)$ between a space
and its dual. Hilbert space inner products are linear in the first
variable.

The class of subquotients is closed under further subspaces and
quotients. Indeed, inverse images under the quotient map identify
subspaces of $E/F$ with $E'/F$, and quotienting by $E'/F$ gives
$E/E'$, where $F\subset E'\subset E$. Moreover
\begin{equation}\label{annihilator}
         (E/F)^*\cong F^\perp/E^\perp
           \qquad(F\subset E\subset D),
\end{equation}
isometrically, with annihilators in $D^*$. Restriction to $E$ maps
$F^\perp$ onto $(E/F)^*$ with kernel $E^\perp$ and preserves the
quotient norm by Hahn--Banach.

\section{The sequence lattice}\label{sec:lattice}

Fix the function $\rho$ of Theorem~\ref{main}. We work with an
integer $r\ge16$ and choose it in terms of $\eps$ at the end.
For $j\ge1$ put
\[
 h(j)=\max\big(\{0\}\cup\{n\in\N:\rho(n)<j\}\big).
\]
The maximum is finite since $\rho$ is nondecreasing and unbounded.
In particular, if we wish to lose only $\rho(n)$ dimensions, then
the cutoff $j=1+\rho(n)$ satisfies $h(j)\ge n$. Define
\begin{equation}\label{parameters}
  \theta=1-\frac1r,\qquad
  m_j=r^2j^2+h(j)^2,\qquad N_j=4m_{2j}.
\end{equation}
The size $m_j$ will be used in a sampling argument. We allow $N_j$
weights at cutoff $j$ so that we can combine $m_i$ weights already
at cutoff $\lceil i/2\rceil$. The term $h(j)^2$ will ensure that
the Euclidean estimate in Section~\ref{sec:geometry} applies in the
required dimensions.

Let $\W$ consist of the weights obtained from
$0$ and the coordinate vectors $e_k$ by finitely many applications of
the following rule, with an arbitrary cutoff $j\ge1$.
\begin{equation}\label{rule}
 w_1,\ldots,w_{N_j}\in\W
 \quad\Longrightarrow\quad
 \theta\ind_{[j,\infty)}\max_{1\le s\le N_j}w_s\in\W .
\end{equation}
The maximum is pointwise and $[j,\infty)$ denotes a coordinate tail.
Repetitions and zero weights are allowed.
All these weights are finitely supported and take values in $[0,1]$.

Define $Y$ as the completion of $c_{00}(\K)$ under the norm
\begin{equation}\label{norm}
             \|y\|_Y^2=\sup_{w\in\W}\sum_{k\ge1}w(k)|y(k)|^2,
             \qquad X=Y^* .
\end{equation}
Indeed, $\|\cdot\|_Y$ is a supremum of weighted Euclidean seminorms and
$\|y\|_\infty\le\|y\|_Y\le |y|_2$ on $c_{00}$. The coordinate vectors
form a normalized $1$-unconditional basis. Formula~\eqref{norm} holds
on the completion by taking initial segments. Write $e_k^*$ for the
coordinate functionals. We identify $x\in X$ with the sequence
$x(k)=x(e_k)$. In particular $x(y)=\sum_k x(k)y(k)$ over either
scalar field.

This is the $2$-convexification of a modified Tsirelson space.
We explain how \eqref{rule} encodes the use of disjoint sets in
\cite[pp.~381--382]{Man}. First, $\W$ is closed under coordinate
restrictions. This holds for the generators, and restriction commutes
with taking finite maxima of nonnegative weights. Partition the support of the maximum on
the tail according to the first weight attaining it at each coordinate.
The maximum there is a sum of at most $N_j$ disjoint restrictions.
Conversely, the sum of disjoint nonnegative weights is their maximum.
Thus the family governing the disjoint restrictions is
$\{\varnothing\}\cup\{F\subset\N:0<|F|\le N_{\min F}\}$, where $F$
records the least elements of the nonempty supports. We use only \eqref{rule} and \eqref{norm} below.

\begin{lemma}\label{geometry}
For disjointly supported $y_1,\ldots,y_d\in Y$ we have
\begin{equation}\label{upper}
           \left\|\sum_{i=1}^d y_i\right\|_Y^2
               \le\sum_{i=1}^d\|y_i\|_Y^2 .
\end{equation}
If all supports lie in $[j,\infty)$ and $d\le N_j$, then also
\begin{equation}\label{tail}
           \left\|\sum_{i=1}^d y_i\right\|_Y^2
               \ge\theta\sum_{i=1}^d\|y_i\|_Y^2 .
\end{equation}
The space $Y$ is reflexive. In particular $X$ is a separable reflexive
sequence lattice with normalized $1$-unconditional basis $(e_k^*)$.
\end{lemma}
\begin{proof}
For each $w\in\W$, disjointness gives
$\sum_k w(k)|\sum_i y_i(k)|^2=\sum_i\sum_k w(k)|y_i(k)|^2$. Taking the supremum gives \eqref{upper}.
For \eqref{tail}, choose $w_i\in\W$ separately for each $y_i$.
Apply \eqref{rule}, padding with zeros if $d<N_j$. The resulting
weight dominates $\theta w_i$ on $\supp y_i$, so
\[
       \left\|\sum_i y_i\right\|_Y^2
       \ge \theta\sum_i\sum_k w_i(k)|y_i(k)|^2 .
\]
Taking the supremum in the $w_i$ gives the claim.

We show first that the coordinate functionals span a dense subspace
of $Y^*$. Otherwise, for some $x\in Y^*$ the norms of its restrictions
to the coordinate tails stay above a number $b>0$. Indeed, these
norms equal $\|x-\sum_{k<j}x(k)e_k^*\|$ for the successive tails.
By density of finite sequences we can choose a finitely supported unit
vector in each new tail with $\operatorname{Re}x(y)>b$, adjusting its
phase if necessary. Starting each tail after the preceding support
gives successive vectors $y_i$. Then \eqref{upper} yields
\[
             db<\operatorname{Re}x\left(\sum_{i=1}^d y_i\right)
                    \le\|x\|\sqrt d ,
\]
which is impossible for large $d$. Thus $(e_k^*)$ is a basis of $X$.
Its normalization and unconditionality follow by duality.

Next suppose that $s_N=\sum_{k\le N}a_ke_k$ satisfies $\sup_N\|s_N\|_Y
\le M$ but is not Cauchy. There are successive disjoint intervals on
which the corresponding sums have norm at least $b>0$. Given $d$,
choose $j$ with $N_j\ge d$ and then choose $d$ such intervals beyond
$j$. Their sum is a coordinate projection of some $s_N$, so its norm
is at most $M$. By \eqref{tail} it is at least $b\sqrt{\theta d}$,
a contradiction. Hence every such series converges.

Finally let $y^{**}\in Y^{**}$ and put $a_k=y^{**}(e_k^*)$.
For $x\in B_X$ we have
\[
            |x(s_N)|=\left|y^{**}\left(\sum_{k\le N}x(k)e_k^*\right)\right|
                     \le\|y^{**}\|.
\]
Thus $s_N$ converges in $Y$ to some $y$. Its image in $Y^{**}$ agrees
with $y^{**}$ on every $e_k^*$, hence on $X$. This proves reflexivity.
\end{proof}

We shall use the duality formula for finite $\ell_2$-sums. For $x_1,\ldots,x_d\in X$ we have
\begin{equation}\label{dualsum}
 \sup_{\sum_j\|y_j\|_Y^2\le1}\left|\sum_j x_j(y_j)\right|
      =\left(\sum_j\|x_j\|_X^2\right)^{1/2}.
\end{equation}
The upper bound follows from Cauchy--Schwarz. For the reverse bound, take unit
vectors on which the $x_j$ nearly attain their norms, choose their
phases to make the values nonnegative, and multiply them by
$\|x_j\|_X/(\sum_k\|x_k\|_X^2)^{1/2}$ when the denominator is nonzero.

\begin{lemma}\label{small}
For every $\eta>0$ and $N\in\N$ there is a nonnegative vector $y\in c_{00}$
supported in $[N,\infty)$ such that $|y|_2=1$ and $\|y\|_Y<\eta$.
\end{lemma}
\begin{proof}
Let $K$ be the closure of $\W$ in $[0,1]^{\N}$ for pointwise
convergence. This is a compact metrizable space. We claim that every
$w\in K$ tends to zero at infinity.

First, each element of $K$ is zero, a coordinate vector, or the result
of one operation \eqref{rule} on elements of $K$. To prove this,
take a sequence from $\W$ converging to $w$. If infinitely many terms
are generators, their limit is zero or a coordinate vector. Otherwise,
consider the cutoffs in the last operations. An unbounded sequence of
cutoffs has a subsequence tending to infinity, giving $w=0$. In the
remaining case pass to a subsequence with a fixed cutoff $j$. By
compactness we may pass to a further subsequence on which each of
the $N_j$ input weights converges. The finite maximum commutes with
pointwise limits, as required.

Now prove by induction on $q\ge0$ that
$\{k:w(k)\ge\theta^q\}$ is finite for every $w\in K$. For $q=0$
only a coordinate vector can attain $1$. At step $q+1$ the level set
of a weight obtained by \eqref{rule} is contained in the union of
the $N_j$ level sets at step $q$ of its input weights. This proves
the claim since $\theta^q\to0$.

The functions $g_k\in C(K,\R)$ defined by $g_k(w)=w(k)$ are bounded
by $1$ and converge pointwise to zero. For any finite signed measure
$\mu$ on $K$, dominated convergence gives $\int g_k\,d\mu\to0$. The
Riesz representation theorem therefore gives weak convergence to zero
in $C(K,\R)$. By Mazur's lemma the norm closure of the convex hull of
$\{g_k:k\ge N\}$ contains zero. Choose finitely supported $b_k\ge0$
on this tail with $\sum_k b_k=1$ and
\[
                    \sup_{w\in K}\sum_k b_k w(k)<\eta^2 .
\]
Taking $y(k)=\sqrt{b_k}$ gives both conclusions by \eqref{norm}.
\end{proof}

For a finite family $x_1,\ldots,x_d$ in a Banach space $V$, write
\[
 R(x_1,\ldots,x_d)=
 \left(\E\left\|\sum_{i=1}^d\varepsilon_i x_i\right\|_V^2\right)^{1/2},
 \qquad Q(x_1,\ldots,x_d)=\left(\sum_{i=1}^d\|x_i\|_V^2\right)^{1/2},
\]
where the $\varepsilon_i$ are independent uniform signs. Type $2$
means $R\le T Q$ for all such families with one constant $T$.
Cotype $2$ means $Q\le C R$ with one constant $C$.

\begin{proposition}\label{type}
The space $X$ fails type $2$ and has cotype $2$. For any finite family
in $X$,
\begin{equation}\label{concave}
 \left(\sum_i\|x_i\|_X^2\right)^{1/2}
 \le \left\|\left(\sum_i|x_i|^2\right)^{1/2}\right\|_X .
\end{equation}
For disjointly supported $x_i$ the right side equals $\|\sum_i x_i\|_X$.
\end{proposition}
\begin{proof}
Suppose $X$ had type $2$ with constant $T$. Unconditionality would give
\[
        \left\|\sum_k a_k e_k^*\right\|_X
          =R\big((a_ke_k^*)_k\big)\le T|a|_2
          \qquad(a\in c_{00}).
\]
For $y$ as in Lemma~\ref{small}, take $a_k=y(k)$ and evaluate the
functional on $y$. Then $1=\sum_k y(k)^2\le T\|y\|_Y$, which is
impossible since $\|y\|_Y$ can be arbitrarily small.

To prove \eqref{concave}, take $y_i\in Y$ and put
$u=(\sum_i|x_i|^2)^{1/2}$ and $v=(\sum_i|y_i|^2)^{1/2}$
coordinatewise. These vectors belong to $X$ and $Y$, respectively,
by domination by the sums of the moduli. Formula~\eqref{norm} gives
\[
       \|v\|_Y^2=\sup_{w\in\W}\sum_i\sum_k w(k)|y_i(k)|^2
                 \le\sum_i\|y_i\|_Y^2.
\]
By Cauchy--Schwarz at each coordinate,
\[
      \left|\sum_i x_i(y_i)\right|\le\sum_k u(k)v(k)
                      \le \|u\|_X\left(\sum_i\|y_i\|_Y^2\right)^{1/2}.
\]
Take the supremum as in \eqref{dualsum}. When supports are disjoint,
$u=|\sum_i x_i|$.

Finally, the scalar Khintchine inequality gives an absolute constant
$C$ such that $u(k)\le C\,\E|\sum_i\varepsilon_i x_i(k)|$ for every
$k$. By lattice monotonicity and the triangle inequality,
\[
       Q(x_1,\ldots,x_d)\le\|u\|_X
       \le C\,\E\left\|\sum_i\varepsilon_i x_i\right\|_X
       \le C R(x_1,\ldots,x_d).
\]
This proves cotype $2$.
\end{proof}

\section{Compactness between subquotients}\label{sec:compact}

We first record two facts about bounded weakly null sequences in $Y$.
Each such sequence has a subsequence satisfying an upper $\ell_2$
estimate. On the other hand, no such sequence can satisfy a lower
$\ell_2$ estimate. We will apply these facts to the two arguments
of a bilinear form.

\begin{lemma}\label{decay}
Let $(a_n)$ be a bounded weakly null sequence in $Y$.
\begin{enumerate}
\item There are a subsequence $(a_{n_i})$ and a constant $C<\infty$
such that $\|\sum_i t_i a_{n_i}\|_Y\le C|t|_2$ for all finitely
supported scalar sequences $t$.
\item For every $\gamma>0$ there is a finitely supported scalar
sequence $t$ with $|t|_2=1$ and $\|\sum_n t_n a_n\|_Y<\gamma$.
\end{enumerate}
\end{lemma}

\begin{proof}
Given $\delta>0$, we can choose a subsequence and successive finite
blocks $u_i$ such that
\[
        \sum_i\|a_{n_i}-u_i\|_Y^2<\delta^2,
        \qquad \|u_i\|_Y\le\|a_{n_i}\|_Y .
\]
Indeed, start with $p_0=0$. Once $p_{i-1}$ is fixed, weak convergence
allows us to choose the next $a_{n_i}$ so that its first $p_{i-1}$
coordinates have norm less than $2^{-i-1}\delta$. Choose $p_i>p_{i-1}$
so that the tail after $p_i$ has norm less than the same bound, and
let $u_i$ be the restriction to $(p_{i-1},p_i]$. By Cauchy--Schwarz,
\[
       \Big\|\sum_i t_i(a_{n_i}-u_i)\Big\|_Y\le\delta |t|_2 .
\]
The disjoint upper estimate \eqref{upper} gives (1) with
$C=\sup_n\|a_n\|_Y+\delta$. Taking $\delta=\gamma/2$ reduces (2)
to the case of bounded successive blocks, which we may rescale to
have norm at most one by dividing them by a common constant.

Let $K$ be the pointwise closure of $\W$ from Lemma~\ref{small}.
For these blocks define continuous functions on $K$ by
\[
            h_i(w)=\sum_k w(k)|u_i(k)|^2 .
\]
By \eqref{norm}, $0\le h_i\le1$. We claim that $h_i(w)\to0$ for
each fixed $w\in K$. The fact that $w(k)\to0$ alone would not
suffice, since we have no uniform bound on $|u_i|_2$.

Fix an integer $d\ge1$. Expand $w$ by the recursion in
Lemma~\ref{small} for $d$ levels, stopping a branch whenever it
reaches zero or a unit vector. Each level has finitely many nodes.
Beyond the supports of all the unit vectors encountered before level
$d$, the only contributions come from the weights $v_1,\ldots,v_s$
at level $d$. Dropping the cutoffs gives
\[
               w(k)\le\theta^d\max_{1\le l\le s}v_l(k)
\]
on this tail, with the empty maximum interpreted as zero.
Choose $j$ in the tail so large that $N_j\ge s$. Rule~\eqref{rule}
holds in $K$ by pointwise continuity for fixed $j$, so
\[
        v=\theta\ind_{[j,\infty)}\max_{1\le l\le s}v_l\in K .
\]
For all sufficiently large $i$, the support of $u_i$ lies in
$[j,\infty)$. Hence $h_i(w)\le\theta^{d-1}h_i(v)\le\theta^{d-1}$.
Letting $d$ tend to infinity proves the claim.

As in Lemma~\ref{small}, bounded pointwise convergence to zero implies
weak convergence to zero in $C(K)$. Thus for any $\eta>0$ there is a
finite convex combination $\sum_i\lambda_i h_i$ of supremum norm
less than $\eta^2$. The supports of the blocks are disjoint, so
\[
      \Big\|\sum_i\sqrt{\lambda_i}\,u_i\Big\|_Y^2
          =\sup_{w\in K}\sum_i\lambda_i h_i(w)<\eta^2 .
\]
The coefficients have Euclidean norm one. After undoing the common
scaling, take $\eta$ small enough to make this block sum have norm
less than $\gamma/2$. The approximation error is at most $\gamma/2$,
which proves (2).
\end{proof}

\begin{proposition}\label{pitt}
Every bounded operator from a subquotient of $Y$ to a subquotient
of $X$ is compact.
\end{proposition}

\begin{proof}
Let $A$ be a subquotient of $Y$ and $Z$ a subquotient of $X$.
By \eqref{annihilator}, $B=Z^*$ is a subquotient of $Y$. Since
$Z$ is reflexive, the given operator has the form $T\colon A\to B^*$.
Let $q\colon U\to A$ and $p\colon V\to B$ be the quotient maps
from closed subspaces $U,V$ of $Y$. It suffices to prove compactness of
\[
                     R=p^*Tq\colon U\longrightarrow V^* .
\]
Indeed, every vector in the unit ball of $A$ has a lift of norm at most
two in $U$, and $p^*$ is an isometry. Thus $p^*T(B_A)$ is contained
in $R(2B_U)$, and relative compactness passes back through $p^*$.

Suppose $R$ is not compact. Choose a sequence in $B_U$ whose images
are separated by some positive distance. By reflexivity
(Lemma~\ref{geometry}), a subsequence converges weakly in $U$.
Subtracting its weak limit and discarding at most one term gives a
bounded weakly null sequence $(a_n)$ with $\|Ra_n\|\ge c>0$.
Adjusting phases if necessary, choose $v_n\in B_V$ with $\operatorname{Re}(Ra_n)(v_n)\ge c/2$.
Pass to a further subsequence on which $v_n$ converges weakly to
some $v\in V$. Since $(Ra_n)(v)\to0$, the vectors $b_n=v_n-v$
satisfy, after discarding finitely many terms,
\[
                   \operatorname{Re}(Ra_n)(b_n)\ge c/4 .
\]

Apply Lemma~\ref{decay}(1) to $(b_n)$ and keep the corresponding
subsequence of $(a_n)$. The upper estimate with constant $C$ persists
under further passage to subsequences. For each fixed $i$, both
$(Ra_i)(b_j)$ and $(Ra_j)(b_i)$ tend to zero as $j\to\infty$.
We can therefore choose the $j$th pair successively so that both
quantities have modulus at most $c\,2^{-i-j}/16$ for every $i<j$.
After relabeling, $\sum_{i\ne j}|(Ra_i)(b_j)|\le c/8$.
For any finitely supported $t$ with $|t|_2=1$, the diagonal terms
contribute at least $c/4$ to the real part below, and the other terms
cost at most $c/8$ since $|t_i\overline{t_j}|\le1$. Thus
\[
     \frac c8
     \le\operatorname{Re}\Big(R\sum_i t_i a_i\Big)
                         \Big(\sum_j\overline{t_j}\,b_j\Big)
     \le C\|R\|\,\Big\|\sum_i t_i a_i\Big\|_Y .
\]
This contradicts Lemma~\ref{decay}(2) for the remaining sequence
$(a_i)$.
\end{proof}

Any subquotient of $Y$ and any subquotient of $X$ are therefore
totally incomparable. Indeed, an isomorphism between infinite-dimensional
subspaces of the two would be compact by Proposition~\ref{pitt}.
The dual of a subquotient on either side is a subquotient on the other.
Consequently no infinite-dimensional subquotient on either side is
isomorphic to its dual. In particular neither space has an
infinite-dimensional Hilbertian subquotient.

\section{The triangular estimate}\label{sec:sampling}

For $j\ge1$ set $c_j=\lceil j/2\rceil$. Call a family
$(y_j)_{j=1}^d$ in $Y$ \emph{triangular} if $y_j(k)=0$ for $k<c_j$.
For a contraction $B=(b_{ij})\colon\ell_2^d\to\ell_2^n$ we seek a
bound on the sum of the squared norms of $\sum_j b_{ij}y_j$ over
the rows $i$. Testing those norms requires $n$ weights, one per row.
To estimate the result by the input norms we need just one weight
per column. The following lemma tells us how to choose the rows
whose weights should be combined in each column.

\begin{lemma}\label{sample}
Let $B=(b_{ij})\colon\ell_2^d\to\ell_2^n$ be a contraction and let
$m_1,\ldots,m_d$ be arbitrary positive integers. For each $j$ take
$m_j$ independent random indices $I_{j,s}$ with distribution
\[
 \Prob(I_{j,s}=i)=|b_{ij}|^2\quad(1\le i\le n),\qquad
 \Prob(I_{j,s}=0)=1-\sum_{i=1}^n|b_{ij}|^2 .
\]
If $u_0=0$ and $0\le u_i\le1$ for $1\le i\le n$, then, for $z\in\K^d$,
\begin{equation}\label{samplebound}
  \sum_{i=1}^n u_i |(Bz)_i|^2
  \le \left(1+\sum_{j=1}^d\frac1{m_j}\right)
       \sum_{j=1}^d |z_j|^2\,\E\max_{1\le s\le m_j} u_{I_{j,s}} .
\end{equation}
\end{lemma}
\begin{proof}
The distribution is well defined since each column of $B$ has
Euclidean norm at most one. First take $u=\ind_A$ for
$A\subset\{1,\ldots,n\}$. Write $P_A$ for coordinate projection and put
\[
 p_j=|P_A Be_j|_2^2=\sum_{i\in A}|b_{ij}|^2,
 \qquad q_j=1-(1-p_j)^{m_j}.
\]
Here $p_j$ is the probability of hitting $A$ in one draw from column
$j$, and $q_j$ is the probability of hitting it at least once in
$m_j$ draws. Thus $q_j=\E\max_s\ind_A(I_{j,s})$.

We use the elementary estimate
\begin{equation}\label{hit}
          \frac1{q_j}\le 1+\frac1{m_jp_j}\qquad(p_j>0).
\end{equation}
Indeed, for $0\le p\le1$ and $m\ge1$ we have
$(1-p)^m\le(1+p)^{-m}\le(1+mp)^{-1}$ by the binomial theorem.
Subtracting from one gives $q_j\ge m_jp_j/(1+m_jp_j)$.

Fix a unit vector $h\in\ell_2^n$ and write
$\gamma_j=\langle P_A Be_j,h\rangle$, with the inner product linear in
the first variable. Contractivity and Cauchy--Schwarz give, respectively,
\[
           \sum_j |\gamma_j|^2=|B^*P_A h|_2^2\le1,
              \qquad |\gamma_j|^2\le p_j .
\]
In particular $\gamma_j=0$ if $q_j=0$. Using the first bound for the
constant term in \eqref{hit} and the second for the remaining term gives
\[
  \sum_{q_j>0}\frac{|\gamma_j|^2}{q_j}
        \le \sum_j|\gamma_j|^2+\sum_{p_j>0}\frac{|\gamma_j|^2}{m_jp_j}
        \le 1+\sum_j\frac1{m_j}.
\]
Weighted Cauchy--Schwarz now gives
\[
 |\langle P_A Bz,h\rangle|^2
     =\left|\sum_{q_j>0} z_j\gamma_j\right|^2
     \le\left(\sum_j q_j|z_j|^2\right)
          \left(\sum_{q_j>0}\frac{|\gamma_j|^2}{q_j}\right).
\]
Taking the supremum over $h$ proves \eqref{samplebound} for indicators.

For general $u$ let $A_t=\{i:u_i>t\}$, $0<t<1$. Use the same
random indices at every level. For each outcome,
\[
 \int_0^1\ind_{A_t}(i)\,dt=u_i,\qquad
 \int_0^1\max_s\ind_{A_t}(I_{j,s})\,dt=\max_s u_{I_{j,s}} .
\]
Integrating the indicator inequality therefore proves the lemma.
\end{proof}

\begin{proposition}\label{estimate}
For a triangular family $(y_j)_{j=1}^d$ in $Y$ and any contraction
$B=(b_{ij})\colon\ell_2^d\to\ell_2^n$, we have
\begin{equation}\label{triangle}
   \sum_{i=1}^n\left\|\sum_{j=1}^d b_{ij}y_j\right\|_Y^2
       \le L_r^2\sum_{j=1}^d\|y_j\|_Y^2,\qquad
   L_r^2=\frac{1+\sum_{j=1}^\infty 1/m_j}{\theta}.
\end{equation}
In particular $L_r^2\le(1+\pi^2/(6r^2))/(1-1/r)$.
\end{proposition}
\begin{proof}
Take arbitrary $w_1,\ldots,w_n\in\W$ and put $w_0=0$.
Draw the indices of Lemma~\ref{sample} once, with $m_j$ as in
\eqref{parameters}. For each $j$ let
\[
        v_j=\theta\ind_{[c_j,\infty)}
                   \max_{1\le s\le m_j} w_{I_{j,s}} .
\]
Since $2c_j\ge j$ and $(m_j)$ is nondecreasing,
$N_{c_j}=4m_{2c_j}\ge m_j$. Thus $v_j\in\W$ by \eqref{rule},
after padding with zeros. It is important here that the same draws
are used at all coordinates. Otherwise the coordinatewise choices
might fail to define a single member of $\W$.

At coordinate $k$ apply \eqref{samplebound} with $u_i=w_i(k)$ and
$z_j=y_j(k)$. Since $y_j(k)=0$ for $k<c_j$, we have
\[
      |y_j(k)|^2\max_s w_{I_{j,s}}(k)
              =\theta^{-1}|y_j(k)|^2 v_j(k)
\]
even at coordinates deleted by the cutoff. Summing over $k$ gives
\begin{align*}
 \sum_{i=1}^n\sum_k w_i(k)\left|\sum_j b_{ij}y_j(k)\right|^2
  &\le L_r^2\sum_{j=1}^d\E\sum_k v_j(k)|y_j(k)|^2\\
  &\le L_r^2\sum_{j=1}^d\|y_j\|_Y^2 .
\end{align*}
All terms being summed are nonnegative. Taking the supremum
independently over $w_1,\ldots,w_n$ gives \eqref{triangle}.
The bound for $L_r^2$ follows from $m_j\ge r^2j^2$ and $\sum_{j\ge1}j^{-2}=\pi^2/6$.
\end{proof}

\begin{remark}\label{walsh}
The support condition in \eqref{triangle} cannot be dropped. To see
this, take $a\in c_{00}$ and choose a power of two $d$ large enough
that $\supp a\subset\{1,\ldots,d\}$. Let $B=(b_{ij})$ be a real
orthogonal matrix with entries $\pm d^{-1/2}$. Such matrices are
obtained from $(1)$ by repeatedly replacing $B$ by
$2^{-1/2}\left(\begin{smallmatrix}B&B\\ B&-B\end{smallmatrix}\right)$.
Put $y_j(k)=b_{kj}a(k)$ for $k\le d$ and zero otherwise. Then
\[
      \sum_j\|y_j\|_Y^2=\|a\|_Y^2,
               \qquad \sum_j b_{ij}y_j=a(i)e_i .
\]
The first equality uses unconditionality and the second uses
orthogonality of the rows. An unrestricted estimate would imply
$|a|_2\le L\|a\|_Y$ for all $a$, contradicting Lemma~\ref{small}.
\end{remark}

\section{A Gaussian estimate in the predual}\label{sec:gaussian}

In Section~\ref{sec:tensor} we shall also need an estimate on $Y$
that does not require triangular supports. For this purpose we
average over Gaussian coefficients. In the real case $g_i$ are
independent real standard Gaussians. In the complex case we take
$g_i=(\xi_i+\mathrm i\eta_i)/\sqrt2$, where all $\xi_i,\eta_i$ are
independent real standard Gaussians. In both cases $\E|g_i|^2=1$.

\begin{lemma}\label{gaussian}
For every finite family $y_1,\ldots,y_d\in Y$ we have
\begin{equation}\label{gauss}
 \E\left\|\sum_{i=1}^d g_i y_i\right\|_Y^2
       \le G_r^2\sum_{i=1}^d\|y_i\|_Y^2,\qquad
 G_r^2=\frac{1}{\theta(1-e^{-r})}+\frac{80}{r}.
\end{equation}
\end{lemma}
\begin{proof}
First suppose that all $y_i$ have finite support. Set
\[
 s(k)^2=\sum_i |y_i(k)|^2,\qquad
 h_k=\frac{|\sum_i g_i y_i(k)|^2}{s(k)^2}
       \quad\text{if }s(k)>0,
\]
with $s(k)\ge0$ and $h_k=0$ when $s(k)=0$. By \eqref{norm},
$\|s\|_Y^2\le\sum_i\|y_i\|_Y^2$. For $s(k)>0$ the random variable
$h_k$ has the law of $|g_1|^2$, by orthogonal or unitary invariance.
In particular $\E h_k\le1$ and $\E h_k^3\le15$. In the real case the
sixth moment is $5\cdot3\cdot1=15$, and in the complex case $|g_1|^2$
is exponential of mean one, with third moment $3!=6$.

Fix $\tau>0$. Choose a random $w\in\W$ satisfying
\[
       \left\|\sum_i g_i y_i\right\|_Y^2
       \le \tau+\sum_k s(k)^2 h_k w(k).
\]
Since $\W$ is countable, we can enumerate it and choose the first
weight satisfying the inequality. This makes the choice measurable.
The weight depends on the Gaussian vector, so we must estimate
$\E[h_k w(k)]$ with that dependence present.

\smallskip
\noindent\emph{The part where $h_k\le r$.}
Fix $k$ and $0\le t\le1$, and put $p=\Prob(w(k)>t)$. Then
\begin{equation}\label{gauss-small}
 \E\big[h_k\ind_{\{h_k\le r\}}\ind_{\{w(k)>t\}}\big]
 \le\min\{1,rp\}
 \le\frac{1-(1-p)^{r^2}}{1-e^{-r}} .
\end{equation}
For the last inequality, use $(1-p)^{r^2}\le e^{-r^2p}$.
The function $u\mapsto1-e^{-ru}$ is concave on $[0,1]$ and
increasing on $[0,\infty)$, so it dominates
$(1-e^{-r})\min\{1,u\}$ at $u=rp$.

Take $r^2$ independent copies $w_1,\ldots,w_{r^2}$ of the entire
random weight. The numerator in \eqref{gauss-small} is the probability
that $\max_i w_i(k)>t$. Integrating over $t$ gives the expectation
of this maximum. Since $N_1\ge r^2$, rule~\eqref{rule} gives
$\theta\max_i w_i\in\W$ for every outcome. Hence
\begin{equation}\label{gauss-first}
 \sum_k s(k)^2\,\E\big[h_kw(k)\ind_{\{h_k\le r\}}\big]
 \le\frac{\|s\|_Y^2}{\theta(1-e^{-r})}.
\end{equation}

\smallskip
\noindent\emph{The part where $h_k>r$.}
Fix $R=2^\ell r$ for an integer $\ell\ge0$. Restrict the weight
to the coordinates where $h_k>R$, setting
$v(k)=w(k)\ind_{\{h_k>R\}}$. This is a member of $\W$ for every
outcome because coordinate restrictions preserve $\W$. Markov's
inequality gives
\[
          \Prob(v(k)>0)\le\Prob(h_k>R)\le 15/R^3 .
\]
For the first $R-1$ coordinates we simply use $s(k)\le\|s\|_Y$
and $0\le v(k)\le1$. This gives
\begin{equation}\label{gauss-prefix}
              \sum_{k<R}s(k)^2\,\E v(k)
               \le\frac{15}{R^2}\|s\|_Y^2 .
\end{equation}

On $[R,\infty)$ we can combine $R^2$ independent copies of $v$,
since $N_R\ge R^2$. For $q=\Prob(v(k)>t)$, $0\le t\le1$, we have
$R^2q\le15/R\le1$. The binomial estimate used in \eqref{hit} gives
\[
        1-(1-q)^{R^2}\ge\frac{R^2q}{1+R^2q}\ge\frac{R^2q}{2}.
\]
Thus, for independent copies $v_1,\ldots,v_{R^2}$, integrating in $t$
gives $\E v(k)\le 2R^{-2}\E\max_i v_i(k)$. By \eqref{rule} at $j=R$,
\begin{equation}\label{gauss-tail}
          \sum_{k\ge R}s(k)^2\,\E v(k)
                 \le\frac{2}{\theta R^2}\|s\|_Y^2 .
\end{equation}

On $R<h_k\le2R$ we have $h_k w(k)\le 2R v(k)$. Multiply the sum
of \eqref{gauss-prefix} and \eqref{gauss-tail} by $2R$ and sum over
$R=r,2r,4r,\ldots$. The total contribution from $h_k>r$ is at most
\[
      2(15+2/\theta)\sum_{\ell=0}^\infty\frac{\|s\|_Y^2}{2^\ell r}
      =\frac{4(15+2/\theta)}{r}\|s\|_Y^2
      \le\frac{80}{r}\|s\|_Y^2 ,
\]
where $\theta\ge15/16$. Together with \eqref{gauss-first}, this gives
\eqref{gauss} upon letting $\tau\downarrow0$. For general $y_i$,
apply the result to their initial segments and use Fatou's lemma
on the left and norm convergence on the right.
\end{proof}

\section{Simultaneous restriction of the two tensor factors}\label{sec:tensor}

Let $E\subset A$ and $G\subset B$ be closed subspaces of Banach spaces.
For an algebraic tensor $u\in A\otimes B$ its projective norm is
\[
 \pi_{A,B}(u)=\inf\left\{\sum_{i=1}^n\|x_i\|_A\|y_i\|_B:
             u=\sum_{i=1}^n x_i\otimes y_i\right\}.
\]
For $u\in E\otimes G$, requiring $x_i\in E$ and $y_i\in G$ gives
$\pi_{E,G}(u)$. We seek a bound $\pi_{E,G}(u)\le C\pi_{A,B}(u)$.
Indeed, a bounded bilinear form $b$ on $E\times G$ induces a linear
functional $\varphi$ on $E\otimes G$ with
$|\varphi(u)|\le\|b\|\pi_{E,G}(u)$. The bound permits a Hahn--Banach
extension $\widetilde\varphi$ to $A\otimes B$ of norm at most
$C\|b\|$ for $\pi_{A,B}$. Then
$(x,y)\mapsto\widetilde\varphi(x\otimes y)$ extends $b$ with the
same bound.

The next lemma converts an arbitrary representation of $u$ into one
with both factors in the prescribed subspaces. It leaves us free to
choose an orthonormal basis. A bar denotes coordinatewise conjugation
on $\ell_2^n$, with no effect over $\R$.

\begin{lemma}\label{both}
Suppose $u\in E\otimes G$ and
$u=\sum_{i=1}^n x_i\otimes y_i$ with $x_i\in A$, $y_i\in B$.
Define $U\colon\ell_2^n\to A$ and $V\colon\ell_2^n\to B$ by
$Ue_i=x_i$ and $Ve_i=y_i$. Put
\[
                 F=(\ker U)^\perp\cap U^{-1}(E).
\]
Then $Uf\in E$ and $V\overline f\in G$ for every $f\in F$.
For every orthonormal basis $f_1,\ldots,f_d$ of $F$ we have
\begin{equation}\label{bothid}
                  u=\sum_{j=1}^d Uf_j\otimes V\overline{f_j}.
\end{equation}
\end{lemma}
\begin{proof}
For $f\in F$ the formula $Ut\mapsto\sum_i t_i\overline{f(i)}$
is well defined since $f\perp\ker U$. This functional on the
finite-dimensional space $\ran U$ extends to some $a^*\in A^*$.
Applying $a^*$ to the first factor of $u\in E\otimes G$ gives
\[
                \sum_i a^*(x_i)y_i=V\overline f\in G .
\]
The inclusion $Uf\in E$ holds by definition.

Let $P$ denote the orthogonal projection onto $F$. For $b^*\in B^*$
put $t=(b^*(y_i))_{i=1}^n$. Applying $b^*$ to the second factor of
$u$ gives $Ut\in E$. Since $U^{-1}(E)=\ker U\oplus F$ orthogonally,
$UPt=Ut$. Expanding $Pt$ in the given basis gives
\[
             Ut=\sum_{j=1}^d b^*(V\overline{f_j})\,Uf_j .
\]
Thus both sides of \eqref{bothid} agree after applying any $b^*$
to the second factor. Such functionals separate the coefficients
in a basis of the finite-dimensional span of the $y_i$, which proves
the identity.
\end{proof}

Put $M_r=\max\{L_r,G_r\}$. We now prove both extension estimates
directly for subquotients.

\begin{proposition}\label{bilin}
Let $D$ be $X$ or $Y$, and let $A$ be a subquotient of $D$.
If $B$ is a subquotient of the same $D$, every bounded bilinear form
on $E\times G$, for closed $E\subset A$ and $G\subset B$, extends to
$A\times B$ with norm at most $M_r^2$ times its original norm.
If $B$ is a Hilbert space, the factor can be taken to be $M_r$.
Consequently every bounded operator from $E$ into a Hilbert space
extends to $A$ with factor $M_r$.
\end{proposition}
\begin{proof}
Fix $0\ne u\in E\otimes G$ and any representation as in
Lemma~\ref{both}. Omit zero terms. Multiplying $x_i$ by
$(\|y_i\|/\|x_i\|)^{1/2}$ and $y_i$ by its reciprocal, we obtain
$\|x_i\|=\|y_i\|$ and hence
\[
          T:=\sum_i\|x_i\|\|y_i\|
              =\sum_i\|x_i\|^2=\sum_i\|y_i\|^2 .
\]
Form $U,V,F$ as in the lemma and let $P$ project orthogonally onto $F$.

\smallskip
\noindent\emph{Lifting the columns.}
Write $A=A_0/A_1$ with $A_1\subset A_0\subset D$. Given $\alpha>0$,
lift each $x_i$ to a vector $\widetilde Ue_i\in A_0$ of norm at most
$(1+\alpha)\|x_i\|$. Extend linearly to obtain $\widetilde U$.
For a second subquotient $B$ of $D$, define $\widetilde V$ in the
same way. In the Hilbert space case put $\widetilde V=V$. Thus
\[
 \max\left\{\sum_i\|\widetilde Ue_i\|^2,\,
 \sum_i\|\widetilde Ve_i\|^2\right\}\le T_\alpha:=(1+\alpha)^2T .
\]
For every $t$ we have $\|Ut\|\le\|\widetilde Ut\|$ and
$\|Vt\|\le\|\widetilde Vt\|$. We keep $F$ and $P$ fixed throughout.
Identity~\eqref{bothid} holds in $A\otimes B$. We need no tensor
identity for the lifted vectors. We use them only to bound the
norms of the factors in \eqref{bothid}.

\smallskip
\noindent\emph{Subquotients of $X$.}
Choose an orthonormal basis of $F$ in the order $f_d,\ldots,f_1$.
At step $j$ the vectors in $F$ orthogonal to the previously chosen
ones form a space of dimension $j$. For $c_j=\lceil j/2\rceil$
impose the conditions
\[
       (\widetilde Uf)(k)=0,\qquad
       (\widetilde V\overline f)(k)=0\qquad (1\le k<c_j).
\]
Omit the second group when $B$ is a Hilbert space. Over $\mathbb C$
conjugate the second equations to make them linear in $f$.
There are at most $2(c_j-1)\le j-1$ linear conditions, so we can
choose a unit solution $f_j$.

Write $f_j=\sum_i b_{ij}e_i$. The matrix $(b_{ij})$ is an isometry.
For $z_j\in Y$ supported in $[c_j,\infty)$, Cauchy--Schwarz and
\eqref{triangle} give
\begin{align*}
 \left|\sum_j(\widetilde Uf_j)(z_j)\right|
 &=\left|\sum_i(\widetilde Ue_i)\left(\sum_j b_{ij}z_j\right)\right|\\
 &\le \sqrt{T_\alpha}
      \left(\sum_i\left\|\sum_j b_{ij}z_j\right\|_Y^2\right)^{1/2}\\
 &\le L_r\sqrt{T_\alpha}\left(\sum_j\|z_j\|_Y^2\right)^{1/2}.
\end{align*}
Projecting each $z_j$ onto its tail preserves the left side and cannot
increase its norm. Hence \eqref{dualsum} gives
\[
          \sum_j\|Uf_j\|^2\le\sum_j\|\widetilde Uf_j\|_X^2
                         \le L_r^2 T_\alpha .
\]
If $B$ is a subquotient of $X$, the conjugate matrix $(\overline{b_{ij}})$ gives
$\sum_j\|V\overline{f_j}\|^2\le L_r^2T_\alpha$ with the same basis.
When $B$ is Hilbert, complete $(\overline{f_j})$ to an orthonormal
basis of $\ell_2^n$. Invariance of the Hilbert--Schmidt norm gives
$\sum_j\|V\overline{f_j}\|^2\le\sum_i\|Ve_i\|^2=T$.
By \eqref{bothid} and Cauchy--Schwarz,
\[
 \pi_{E,G}(u)\le
   \left(\sum_j\|Uf_j\|^2\right)^{1/2}
   \left(\sum_j\|V\overline{f_j}\|^2\right)^{1/2}.
\]
This gives $L_r^2T_\alpha$ for two subquotients and $L_rT_\alpha$
for a Hilbert second factor.

\smallskip
\noindent\emph{Subquotients of $Y$.}
Let $g$ be a standard Gaussian vector in $\K^n$, circular in the
complex case, with $\E gg^*=I$. Then $\E(Pg)(Pg)^*=P$. Expanding
in coordinates and using $P=\sum_j f_j f_j^*$ in any orthonormal
basis of $F$, we obtain
\[
 \E\big[UPg\otimes V\overline{Pg}\big]
    =\sum_{i,k}P_{ik}\,x_i\otimes y_k
    =\sum_j Uf_j\otimes V\overline{f_j}=u .
\]
Both random factors lie in the prescribed subspaces by
Lemma~\ref{both}. The expectation is taken in a finite-dimensional
subspace of $E\otimes G$. Consequently
\[
 \pi_{E,G}(u)
 \le \E\big[\|UPg\|\,\|V\overline{Pg}\|\big]
 \le \big(\E\|UPg\|^2\big)^{1/2}
      \big(\E\|V\overline{Pg}\|^2\big)^{1/2}.
\]

The Gaussian vectors $Pg$ and $(I-P)g$ are independent and centered,
as is seen in an orthonormal basis adapted to $F$. Hence
$\E[g\mid Pg]=Pg$. Conditional Jensen's inequality and \eqref{gauss}
give
\[
 \E\|UPg\|^2\le \E\|\widetilde UPg\|_Y^2
       \le \E\|\widetilde Ug\|_Y^2
       \le G_r^2\sum_i\|\widetilde Ue_i\|_Y^2\le G_r^2T_\alpha .
\]
Likewise $\E[\overline g\mid Pg]=\overline{Pg}$, and $\overline g$
has the same law as $g$. This gives the same bound for the second
factor when $B$ is a subquotient of $Y$. When $B$ is Hilbert we have
$\E\|V\overline{Pg}\|^2\le\E\|V\overline g\|^2=\sum_i\|Ve_i\|^2=T$.
The resulting bounds are $G_r^2T_\alpha$ and $G_rT_\alpha$,
respectively.

In both cases let $\alpha\downarrow0$ and take the infimum over
the original representations of $u$. This proves the projective
norm comparisons and hence the bilinear extension assertions.

Finally, given $S\colon E\to H$ with $H$ Hilbert, apply the second
assertion to $b(x,h^*)=h^*(Sx)$ on $E\times H^*$. Its extension
$\widetilde b$ defines an operator $A\to H^{**}=H$ by
$x\mapsto\widetilde b(x,\cdot)$. This operator agrees with $S$ on $E$
and has norm at most $M_r\|S\|$.
\end{proof}

\section{Euclidean subspaces with prescribed dimension loss}\label{sec:geometry}

Let $D$ be $X$ or $Y$, and let $D_j$ consist of the vectors in $D$
supported on $[j,\infty)$. Put $a=\theta^{-1/2}$. We first estimate
the Euclidean distortion of a whole finite-dimensional space when it
lies in a quotient of $D_j$. We will then explain how to pass from
a quotient of $D$ to a quotient of $D_j$ at a cost of at most $j-1$
dimensions.

\begin{lemma}\label{tailgeometry}
Let $E$ be a $d$-dimensional subspace of a quotient of $D_j$, with $d\ge1$.
If $d^2+1\le N_j$, then $d(E,\ell_2^d)\le a$.
\end{lemma}
\begin{proof}
First we show that every scalar contraction
$B=(b_{i\ell})\colon\ell_2^s\to\ell_2^t$ with $s,t\le N_j$ satisfies
\begin{equation}\label{tailmix}
 \sum_{i=1}^t\left\|\sum_{\ell=1}^s b_{i\ell}z_\ell\right\|^2
       \le a^2\sum_{\ell=1}^s\|z_\ell\|^2
\end{equation}
for arbitrary $z_1,\ldots,z_s$ in $D_j$ or in any quotient of $D_j$.
For $D=Y$, choose $w_1,\ldots,w_t\in\W$. At each $k\ge j$ we have
\[
 \sum_{i=1}^t w_i(k)\left|\sum_{\ell=1}^s b_{i\ell}z_\ell(k)\right|^2
 \le \max_{i\le t}w_i(k)\sum_{\ell=1}^s|z_\ell(k)|^2
\]
by contractivity of $B$. By \eqref{rule}, after padding with zeros,
$\theta\ind_{[j,\infty)}\max_{i\le t}w_i$ belongs to $\W$.
Sum over $k$ and take the supremum independently in the $t$ weights.
Formula~\eqref{norm} gives \eqref{tailmix} on $Y_j$.

The contractive tail projection identifies $Y_j^*$ isometrically
with $X_j$. The transpose $B^t$ is also a contraction, since it is
the coordinatewise conjugate of $B^*$. Applying the estimate for
$B^t$ on $Y_j$ and taking the dual of the finite $\ell_2$-sums gives
\eqref{tailmix} for $B$ on $X_j$. In a quotient, lift each $z_\ell$
to a vector of norm at most $\|z_\ell\|+\delta$, apply the estimate
to the lifts and let $\delta\downarrow0$.

\smallskip
\noindent\emph{From the matrix estimate to a Euclidean norm.}
The next argument produces two lists of vectors in $E$ related by
a unitary matrix. The ratio of the sums of their squared norms will
be exactly the square of the Banach--Mazur distance.
On $E$ choose a Euclidean norm $|\cdot|$ for which
\[
          |x|\le\|x\|\le\lambda|x|,\qquad
          \lambda=d(E,\ell_2^d).
\]
Such a norm exists. Indeed, after normalizing the first inequality,
a minimizing sequence with distortion bounded by $C$ has squared
norms between $C^{-2}\|x\|^2$ and $\|x\|^2$. The matrices of these
quadratic forms lie in a compact set of positive definite matrices.
Both bounds are attained on the Euclidean unit sphere. Otherwise
the ratio of the maximum of $\|x\|$ on this sphere to its minimum
would be strictly less than $\lambda$.

Identify $(E,|\cdot|)$ with $\ell_2^d$. We claim that the convex
hulls of the two sets
\[
 \{uu^*:|u|=1,\ \|u\|=1\}, \qquad
 \{vv^*:|v|=1,\ \|v\|=\lambda\}
\]
intersect. If they were disjoint, strict separation in the real
space of self-adjoint matrices would give a self-adjoint matrix $C$
with $u^*Cu<0$ and $v^*Cv>0$ at the respective contacts. Here we use
the trace pairing and subtract a scalar multiple of the identity
from the separating matrix, since all the contact matrices have
trace one. For small $\delta>0$ set
$|x|_\delta^2=|x|^2+\delta x^*Cx$. On the original unit sphere,
the ratio $\|x\|/|x|_\delta$ is strictly greater than one near the
first contact set and strictly less than $\lambda$ near the second.
Indeed, the signs of $x^*Cx$ persist on fixed neighborhoods of
these sets. Outside each neighborhood the corresponding inequality
already has a uniform strict margin at $\delta=0$, so it persists
for small $\delta$. Thus the quotient of the maximum ratio by the
minimum ratio is less than $\lambda$, a contradiction.

The real dimension of the self-adjoint matrices is at most $d^2$.
By Carath\'eodory's theorem a common point of the two hulls has
representations
\[
       \sum_{i=1}^s\alpha_i u_i u_i^*
       =\sum_{i=1}^s\beta_i v_i v_i^*,\qquad s\le d^2+1,
\]
where $\alpha$ and $\beta$ are probability vectors, padded with zeros
if necessary. Let $U,V$ have columns $\sqrt{\alpha_i}u_i$ and
$\sqrt{\beta_i}v_i$, respectively. Since $UU^*=VV^*$, the map
$U^*x\mapsto V^*x$ is a well-defined isometry between their adjoint
ranges. Extend it to a unitary on $\ell_2^s$ and denote its adjoint
by $Q$. Then $V=UQ$. Thus $Q^t$ takes the list of columns of $U$
to that of $V$. Applying \eqref{tailmix} in $E$ gives
\[
   \lambda^2=\sum_i\beta_i\|v_i\|^2
      \le a^2\sum_i\alpha_i\|u_i\|^2=a^2 . \qedhere
\]
\end{proof}

\begin{proposition}\label{dimensionloss}
Let $A$ be a subquotient of $D$ and let $H\subset A$ have dimension
$n\ge1$. There are a subspace $W\subset H$ and a projection
$P\colon A\to W$ such that
\[
 \begin{split}
 n-\dim W&\le\min\{\rho(n),\lfloor n/r\rfloor\},\\
 d(W,\ell_2^{\dim W})&\le aM_r,\qquad \|P\|\le aM_r^2 .
 \end{split}
\]
\end{proposition}
\begin{proof}
Write $A=A_0/F$ with $F\subset A_0\subset D$ closed. We regard $A$
as a subspace of $Z=D/F$, since the quotient norm in both spaces
is the distance to $F$. Put
\[
              j=1+\min\{\rho(n),\lfloor n/r\rfloor\}.
\]
If $j-1=\rho(n)$, then $n\le h(j)$ by definition of $h$. Otherwise
$n<rj$. In both cases $n^2\le m_j$, so $n^2+1\le N_j$.

Let $L\subset Z$ be the image of the span of the first $j-1$
coordinate vectors of $D$, and let $q\colon Z\to Z/L$ be the quotient
map. Quotienting $D$ by those initial coordinates gives $D_j$
isometrically, since the tail projection is contractive. Taking
the further quotient by the image of $F$ gives $Z/L$. This image
is closed because the sum of $F$ and a finite-dimensional subspace
is closed. Thus $Z/L$ is a quotient of $D_j$.

Put $V=qH$ and $d=\dim V$. Since $\dim L\le j-1<n$, we have
$1\le d\le n$. Lemma~\ref{tailgeometry} gives an isomorphism
$J\colon V\to\ell_2^d$ with $\|J\|=1$ and $\|J^{-1}\|\le a$.
We need a linear lifting of $V$ that agrees with the original
vectors of $H$ on a large subspace.

Set $R=q^{-1}(V)=H+L$ and $Q=q|_R\colon R\to V$. Every representative
in $Z$ of a point in $V$ belongs to $R$, so $Q$ induces the given
quotient norm on $V$. Hence $Q^*$ is an isometry. Moreover $R^*$
is a quotient of $Z^*=F^\perp\subset D^*$ by Hahn--Banach. Apply
the Hilbert-valued extension estimate of Section~\ref{sec:tensor}
on this subquotient of $D^*$ to the map
\[
       Q^*v^*\longmapsto (J^{-1})^*v^*
                 \quad(v^*\in V^*).
\]
It has norm at most $a$, so it extends to an operator
$B\colon R^*\to(\ell_2^d)^*$ of norm at most $aM_r$. Taking adjoints
in $BQ^*=(J^{-1})^*$ gives $QB^*=J^{-1}$, since $R$ and $V$ are
finite-dimensional. In particular $S=B^*J$ is a right inverse of $Q$.

For $x\in H$ the difference $x-Sqx$ belongs to $L$. Consequently
\[
        W=\{x\in H:x=Sqx\}
        \quad\text{has codimension at most }\dim L\le j-1
        \text{ in }H.
\]
For $x\in W$ we have $x=B^*Jqx$, whence
\[
           |Jqx|_2\le\|x\|\le aM_r|Jqx|_2 .
\]
This proves the distortion bound. Apply Proposition~\ref{bilin}
again, now on $A$, to extend $T=Jq|_W$ to an operator
$\widetilde T\colon A\to T(W)$ of norm at most $M_r$. The range
$T(W)$ carries the induced Hilbert norm. Thus
$P=T^{-1}\widetilde T$ fixes $W$, takes values in $W$ and has norm
at most $aM_r^2$.
\end{proof}

\subsection*{Consequences for the ambient spaces}
Proposition~\ref{dimensionloss} retains at least $(1-1/r)n$
dimensions, with uniform bounds on the distortion and on the
projection from $A$. This is the proportional subspace criterion
for $A$ to be a weak Hilbert space \cite{Pisier}. By Johnson and Pisier \cite{JP},
$A$ has the proportional uniform approximation property, hence the
approximation property. Since $A$ is separable and reflexive, it
has the metric approximation property by Grothendieck's theorem
\cite{Groth}. Thus on every compact subset of $A$ the identity can
be approximated uniformly by finite-rank contractions.

We can also see superreflexivity directly from Lemma~\ref{tailgeometry}.
Take $j=1$ and apply the lemma to the span of two unit vectors $x,y$
in $D$. With $|\cdot|\le\|\cdot\|\le a|\cdot|$ on this span, the
parallelogram identity gives
\[
 \|x+y\|^2+\|x-y\|^2\le 2a^2(|x|^2+|y|^2)\le4a^2 .
\]
Thus $\min\{\|x+y\|,\|x-y\|\}\le\sqrt{2}\,a<2$ since $r\ge16$.
The same bound holds in every space $V$ finitely representable in $D$.
Indeed, for unit vectors $u,v\in V$ and any $\delta>0$ there is an
embedding $T$ of their span into $D$ with $\|T\|=1$ and
$\|T^{-1}\|\le1+\delta$. The displayed inequality holds throughout
the unit ball of $D$. Apply it to $Tu,Tv$ to obtain
$\min\{\|u+v\|,\|u-v\|\}\le(1+\delta)\sqrt2\,a$, and let $\delta$
tend to zero.
Every such space is therefore uniformly nonsquare and hence reflexive
by James's theorem \cite{James}. This proves superreflexivity of $D$.

\begin{corollary}[The threshold for dimension loss]\label{sharp}
Let $\rho\colon\N\to\{0,1,\ldots\}$ be nondecreasing. Consider the
following condition on a Banach space $Z$. There exists $C<\infty$
such that each $n$-dimensional subspace $H\subset Z$ contains a
subspace $W$ of codimension at most $\rho(n)$ in $H$ with
$d(W,\ell_2^{\dim W})\le C$. This condition forces $Z$ to be
isomorphic to a Hilbert space if and only if $\rho$ is bounded.
\end{corollary}
\begin{proof}
Suppose first that $\rho\le k$. Given $H$ and $W$ as above, put
$s=\dim(H/W)\le k$ and let $q\colon H\to H/W$ be the quotient map.
If $s=0$, $H$ already has distortion at most $C$. Otherwise choose
an Auerbach basis $(z_i,z_i^*)_{i=1}^s$ of $H/W$, so that
$\|z_i\|=\|z_i^*\|=1$. Lift $z_i$ to $x_i\in H$ of norm at most two.
Then $Sz=\sum_i z_i^*(z)x_i$ satisfies $qS=I$ and $\|S\|\le2s$.
The maps
\[
          x\longmapsto(x-Sqx,qx),\qquad (w,z)\longmapsto w+Sz
\]
are inverse isomorphisms between $H$ and $W\oplus_2(H/W)$, with
norms bounded in terms of $k$ alone. The coordinate map
$z\mapsto(z_i^*(z))_i$ into $\ell_2^s$ and its inverse each have
norm at most $\sqrt{s}$. Thus $d(H,\ell_2^n)$ is bounded by a
constant $C'$ depending only on $C$ and $k$.

For each finite-dimensional $H\subset Z$ choose an inner product
with $\|x\|^2\le\langle x,x\rangle_H\le(C')^2\|x\|^2$ on $H$.
Take an ultrafilter on these subspaces containing, for every
finite-dimensional $E\subset Z$, the set of all $H$ containing $E$.
Such sets have the finite intersection property, since a finite sum
of finite-dimensional spaces is finite-dimensional. For fixed $x,y$
the values $\langle x,y\rangle_H$ are defined on a set in the
ultrafilter and bounded there by $(C')^2\|x\|\|y\|$. Their ultralimit
defines an inner product on $Z$. Indeed, each inner product identity
involves only finitely many vectors and holds on every $H$ containing
their span. The same two norm bounds pass to the limit, so $Z$ is
isomorphic to a Hilbert space.

If $\rho$ is unbounded, construct $X$ with this choice of $\rho$.
Proposition~\ref{dimensionloss} gives the required condition on $X$,
while Proposition~\ref{type} rules out a Hilbert space isomorphism.
In fact, by Proposition~\ref{pitt}, $X$ has no infinite-dimensional
Hilbertian subquotient. The distortion and projection bounds in
Proposition~\ref{dimensionloss} both tend to one as $r\to\infty$.
\end{proof}

\section{A compact operator with no bounded extension}\label{sec:graph}

By Proposition~\ref{type} and \cite[Theorem~2.5(ii)]{CN}, $X$ fails
the MEP. We now exhibit a compact operator witnessing this failure.
The finite-dimensional construction is a version of the graph
argument in the proof of \cite[Theorem~2.4]{CN}.

\subsection*{A finite-dimensional lower bound}
Choose $y\ge0$ as in Lemma~\ref{small} with $|y|_2=1$ and
$\|y\|_Y<1$. Set
\[
  I=\supp y,\qquad \delta=\sqrt{\|y\|_Y},\qquad
  X_I=\spanof\{e_i^*:i\in I\},\qquad H_I=\ell_2(I).
\]
We identify $X_I$ and $H_I$ with $\K^I$ as vector spaces and write
$y_i=y(i)$. Give the same vector space a third norm,
\begin{equation}\label{target}
         \|z\|_{Z_I}=\max\left\{|z|_2,\,
                     \delta^{-1}\sum_{i\in I}y_i|z_i|\right\}.
\end{equation}
Consider the subspace and operator
\[
 G_I=\{(\delta z,z):z\in\K^I\}\subset X_I\oplus_\infty H_I,
              \qquad T_I(\delta z,z)=z\in Z_I .
\]
Here $\oplus_\infty$ denotes the maximum of the two norms.
The second component of the graph controls $|z|_2$. The first
controls the other term in \eqref{target}, since
\[
       \delta^{-1}\sum_i y_i|z_i|
         \le\delta^{-1}\|y\|_Y\|z\|_X
         =\|\delta z\|_X .
\]
Thus $T_I$ is a contraction.

\begin{lemma}\label{cost}
Every extension of $T_I$ to $X_I\oplus_\infty H_I$ has norm at least
$1/(2\delta)$.
\end{lemma}
\begin{proof}
Write an extension of norm $K$ as $(x,h)\mapsto Ax+Bh$.
Its restriction to the graph gives $\delta A+B=\mathrm{Id}$ on
$\K^I$. We estimate the diagonal entries in this identity with
weights $y_i^2$, which sum to one.

First, $|A_{ii}|\le |Ae_i^*|_2\le\|Ae_i^*\|_{Z_I}\le K$.
For the other term take $v=(\varepsilon_i y_i)_{i\in I}$ with
independent uniform signs. Since $|v|_2=1$, \eqref{target} gives
$\sum_i y_i|(Bv)_i|\le\delta K$ for every choice of signs.
On expanding the expectation, each off-diagonal term vanishes because
$\E\varepsilon_i\varepsilon_j=0$ for $i\ne j$. Hence
\[
     \left|\sum_i y_i^2 B_{ii}\right|
        =\left|\E\sum_i\varepsilon_i y_i(Bv)_i\right|
        \le\E\sum_i y_i|(Bv)_i|\le\delta K .
\]
Combining the two estimates yields
\[
          1=\left|\sum_i y_i^2(\delta A_{ii}+B_{ii})\right|
               \le\delta K+\delta K . \qedhere
\]
\end{proof}

\subsection*{Realizing the graph inside the sequence lattice}
Choose $j>\max I$ with $N_j\ge |I|$, and a set $J\subset[j,\infty)$
of cardinality $|I|$. For $u$ supported on $J$, apply \eqref{tail}
to the family $(u(k)e_k)_{k\in J}$. Together with \eqref{norm} this gives
\[
                 \sqrt\theta\,|u|_2\le\|u\|_Y\le |u|_2 .
\]
Since projection onto $J$ is contractive, a functional supported in
$J$ has the same norm on $Y$ as on this coordinate subspace. Taking
dual norms gives
\[
                      |x|_2\le\|x\|_X\le\theta^{-1/2}|x|_2
                      \qquad (x\in X_J).
\]
Fix a bijection from $I$ onto $J$ and let $U_I\colon H_I\to X_J$
copy coordinates according to this bijection. The map
$Q_I(x,h)=x+U_Ih$ satisfies
\begin{equation}\label{copy}
       \max\{\|x\|_X,|h|_2\}\le\|Q_I(x,h)\|_X
       \le (1+\theta^{-1/2})\max\{\|x\|_X,|h|_2\}.
\end{equation}
The lower bound follows by projecting onto $I$ and $J$ separately.
The upper bound follows from the triangle inequality.

\begin{proposition}\label{witness}
For the space $X$ of Section~\ref{sec:lattice} there are a subspace
$E_0\subset X$, a separable reflexive Banach sequence lattice $Z$ of
cotype $2$ and a compact contraction $S_0\colon E_0\to Z$ that has no
bounded extension to $X$.
\end{proposition}
\begin{proof}
Repeat the preceding construction with
$\delta_n=\sqrt{\|y^{(n)}\|_Y}<2^{-2n}$. This is possible by
Lemma~\ref{small}, taking the next vector beyond $I_n\cup J_n$
after step $n$. Thus the sets $I_n\cup J_n$ are successive and
disjoint. Write $G_n,T_n,Q_n,Z_n$ for the resulting graphs, maps
and target spaces. Put
\[
       Z=\left(\bigoplus_{n\ge1} Z_n\right)_2,\qquad
       E_0=\overline{\operatorname{span}}\bigcup_{n\ge1} Q_n(G_n)\subset X .
\]
The norm in $Z$ is $(\sum_n\|z_n\|_{Z_n}^2)^{1/2}$. As an
$\ell_2$-sum of finite-dimensional sequence lattices, $Z$ is a
separable reflexive sequence lattice.

To check cotype $2$ uniformly, observe that each $Z_I$ embeds
isometrically into $\ell_2(I)\oplus_\infty\ell_1(I)$ by
\[
                    z\longmapsto
                    \big(z,\delta^{-1}(y_i z_i)_{i\in I}\big).
\]
The Euclidean spaces have cotype $2$ with constant one. For
$z_1,\ldots,z_d\in\ell_1(I)$, the triangle inequality in $\ell_2^d$
and the scalar Khintchine inequality give
\[
 \left(\sum_j\|z_j\|_1^2\right)^{1/2}
 \le\sum_{i\in I}\left(\sum_j|z_j(i)|^2\right)^{1/2}
 \le C\,\E\left\|\sum_j\varepsilon_j z_j\right\|_1 .
\]
The constant is independent of $I$. A common cotype $2$ bound passes
to an $\ell_2$-sum by squaring the cotype inequalities in each
component and summing. For a two-term sum we have
$\max\{a,b\}\le\sqrt{a^2+b^2}\le\sqrt2\max\{a,b\}$ for $a,b\ge0$. It follows first that the $Z_n$ have
uniformly bounded cotype $2$ constants and then that $Z$ has cotype $2$.

We scale the operators $T_n$ by numbers $\alpha_n$ that tend to zero
but satisfy $\alpha_n/\delta_n\to\infty$. The first condition gives
compactness and the second preserves the obstruction to extension.
Take $\alpha_n=\sqrt{\delta_n}$ and define on finite sums
\begin{equation}\label{compact}
      S_0\left(\sum_n Q_n g_n\right)=(\alpha_n T_n g_n)_n,
                         \qquad g_n\in G_n .
\end{equation}
Disjointness and injectivity of $Q_n$ make the representation unique.
By contractivity of $T_n$, \eqref{copy} and \eqref{concave},
\[
      \sum_n\|T_n g_n\|_{Z_n}^2
       \le\sum_n\|Q_ng_n\|_X^2
       \le\left\|\sum_n Q_ng_n\right\|_X^2 .
\]
Thus \eqref{compact} extends by continuity to a contraction on $E_0$.
Deleting all output blocks after $N$ changes it in operator norm by
at most $\sup_{n>N}\alpha_n$, which tends to zero. The truncations
have finite rank, so $S_0$ is compact.

Suppose $A\colon X\to Z$ were a bounded extension. With $\pi_n$ the
$n$th coordinate projection of $Z$, the operator
$\alpha_n^{-1}\pi_n A Q_n$ extends $T_n$. By Lemma~\ref{cost}
and \eqref{copy},
\[
      (1+\theta^{-1/2})\|A\|
      \ge \frac{\alpha_n}{2\delta_n}
      =\frac1{2\sqrt{\delta_n}}
      \longrightarrow\infty .
\]
This contradicts the boundedness of $A$.
\end{proof}

\medskip
\begin{proof}[Proof of Theorem~\ref{main}]
Fix $\rho$. The estimates \eqref{triangle} and \eqref{gauss} give
$M_r=\max\{L_r,G_r\}\to1$ as $r\to\infty$, uniformly in the choice
of $\rho$. Also $a=(1-1/r)^{-1/2}\to1$.
Choose an integer $r\ge16$ so large that
\[
             \frac1r\le\eps,\qquad aM_r^2\le1+\eps .
\]
Use the space $X=Y^*$ constructed with these parameters. By
Lemma~\ref{geometry} we can identify $X^*$ with $Y$.
Section~\ref{sec:geometry} proves superreflexivity.
Proposition~\ref{pitt} and its consequences give part~\eqref{it:compact}.
Since $1\le M_r\le M_r^2\le aM_r^2$, Proposition~\ref{bilin} gives
parts~\eqref{it:bilinear} and~\eqref{it:hilbert}. Propositions
\ref{type} and~\ref{witness} give part~\eqref{it:type}.
Finally, in Proposition~\ref{dimensionloss} the dimension loss is at
most $\min\{\rho(n),\lfloor n/r\rfloor\}$ and both constants are at
most $aM_r^2$. This proves the estimates of part~\eqref{it:geometry}. Their
consequences for weak Hilbert spaces and the approximation property
were established in Section~\ref{sec:geometry}.
\end{proof}

\section*{Acknowledgment}
GPT-Astra 6.3 generated the initial draft. OpenAI Codex revised the
arguments and proofs and prepared the present \LaTeX{} source.
The author's role was limited to providing the prompts.
The author contributed no original mathematical work or text.

\end{document}